\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,left=.96in,right=.96in,top=.77in,bottom=.77in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{1655A5}
\newcommand{\papertitle}{Rational relations among sparse Lambert sums}
\usepackage[colorlinks=true,allcolors=linkblue,pdftitle={\papertitle},
  pdfauthor={twinheterodox},pdfsubject={Irrationality of Lambert series with signed integer coefficients}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\lcm}{lcm}
\title{\vspace{-14pt}\Large\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{November 29, 2026}

\begin{document}
\maketitle
\vspace{-.7\baselineskip}
\begin{abstract}
Fix an integer \(b\ge2\). For signed integer weights \(a_d\) with
\(\sum_{d\ge1}|a_d|/d<\infty\), we prove that
\(\sum_{d\ge1}a_d/(b^d-1)\) is rational exactly when \(a_d\) vanishes
eventually. The exponents may have arbitrary common factors.
A rational linear combination of such sums is rational
precisely when its combined coefficients vanish at every sufficiently
large exponent. In particular, two subseries have irrational difference
if their set of disagreements is infinite and has finite reciprocal sum.
\end{abstract}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}

\section{Rational differences}\label{sec:intro}

Choose any two subseries of \(\sum_{n\ge1}1/(2^{n^2}-1)\). Changing
finitely many choices changes the sum by a rational number. Can
infinitely many changes have the same effect? Each infinite selection
has an irrational sum by the reciprocal-summability criterion of Erd\H{o}s
and Cook \cite[p.~222]{erdos}, \cite[Theorem~A.1]{cook}, since
\(\sum_n 1/n^2<\infty\). Two irrational numbers, however, can differ by a
rational number. We show that the difference is irrational whenever the
selections disagree infinitely often.

Fix an integer \(b\ge2\). For a sequence of integers \(a=(a_d)_{d\ge1}\),
write
\[
 S(a)=\sum_{d\ge1}\frac{|a_d|}{d},
 \qquad L_b(a)=\sum_{d\ge1}\frac{a_d}{b^d-1}.
\]
If \(S(a)<\infty\), then \(|a_d|\le dS(a)\), so \(L_b(a)\) converges
absolutely. The support of \(a\) is the set of \(d\) with \(a_d\ne0\).

\begin{theorem}\label{thm:main}
For every integer \(b\ge2\) and every integer sequence \(a\) with
\(S(a)<\infty\), the value \(L_b(a)\) is rational if and only if
\(a\) has finite support.
\end{theorem}

\begin{corollary}\label{cor:sets}
Suppose \(A,B\subseteq\N=\{1,2,\ldots\}\) and their symmetric
difference \(A\mathbin{\triangle}B\) satisfies
\(\sum_{d\in A\mathbin{\triangle}B}1/d<\infty\). Then
\[
 \sum_{d\in A}\frac1{b^d-1}-\sum_{d\in B}\frac1{b^d-1}\in\Q
 \quad\Longleftrightarrow\quad A\mathbin{\triangle}B\ \text{is finite}.
\]
\end{corollary}
Both subseries converge absolutely for arbitrary \(A,B\). Common
terms cancel, leaving coefficients \(\ind_A(d)-\ind_B(d)\) supported
on \(A\mathbin{\triangle}B\). For example, both selections can contain
every nonsquare. Infinitely many disagreements on the squares still
force an irrational difference. More generally, for integer sequences
\(a^{(1)},\ldots,a^{(m)}\) of finite \(S\) and scalars \(q_j\in\Q\),
\begin{equation}\label{eq:relations}
 \sum_{j=1}^m q_j L_b(a^{(j)})\in\Q
 \quad\Longleftrightarrow\quad
 \sum_{j=1}^m q_j a^{(j)}_d=0\quad\text{for all sufficiently large }d.
\end{equation}
Clear the denominators of the \(q_j\) and apply Theorem~\ref{thm:main}
to the combined sequence. When its support is finite, the surviving terms
give the rational value explicitly. In particular, partitioning any
infinite set of finite reciprocal sum into finitely many infinite pieces
gives Lambert sums linearly independent over \(\Q\) together with \(1\).

\paragraph{Earlier results.}
Erd\H{o}s proved the indicator case for pairwise coprime exponents and
stated that coprimality could be omitted \cite[p.~222]{erdos}. Cook
proved that extension for every integer \(b\ge2\)
\cite[Appendix~A]{cook}. His proof also gives the theorem for unbounded
nonnegative integer coefficients, as we explain in
Section~\ref{sec:grid}. Kova\v{c} and Tao observed that distinct
indicator subseries have distinct sums even without a sparseness
condition \cite[Remark~4.1]{kt}. Corollary~\ref{cor:sets} decides when
their difference can take \emph{any} rational value under reciprocal
summability.

Jha's finite-support criterion \cite[Theorem~1.1]{jha} permits signed
coefficients at prime powers \(p^k\). It assumes bounded coefficients at
the primes and weighted absolute summability at higher prime powers.
At the primes it also covers the case of divergent reciprocal weight.
Duverney and Tachiya \cite[Theorems~1.1--1.2]{dt} obtain rationality
and independence criteria through divisibility conditions on the
coefficients of \(b^{-n}\), which here are \(\sum_{d\mid n}a_d\).
Our hypothesis is on the original \(a_d\). It allows signed coefficients
at products of distinct primes and places no restriction on how the
supported exponents divide one another.

\paragraph{Idea of the proof.}
If \(QL_b(a)\in\Z\), multiplying by powers of \(b\) and removing
integers gives a family of values in \(Q^{-1}\Z\). To test the
coefficient at \(d=pq\), with \(p,q\) distinct primes, we vary the
residues at \(p\) and \(q\) independently. Subtracting in each
coordinate gives a four-term difference. An exponent missing one of
the two primes contributes equally with opposite signs and disappears.
Every multiple of \(pq\) survives this operation, potentially
infinitely many. We choose the residues so that the \(pq\)-term at one
corner outweighs the sum of all remaining contributions in absolute
value. The resulting grid point is nonzero and tends to zero along
large supported exponents, contradicting the spacing \(1/Q\).

\section{A rational grid on prescribed residues}\label{sec:grid}

For an integer \(n\ge0\), let \([n]_e\in\{0,\ldots,e-1\}\) denote its
least residue modulo \(e\). Put
\begin{equation}\label{eq:kernel}
 T_e(n)=\frac{b^{[n]_e}}{b^e-1}
       =\sum_{j\ge1}b^{-j}\ind_{e\mid n+j},
 \qquad F(n)=\sum_{e\ge1}a_e T_e(n).
\end{equation}
The first positive \(j\) in the geometric sum is \(e-[n]_e\). For
\(e>n\) we have \([n]_e=n\), so the series for \(F(n)\) converges
absolutely. For \(e\le n\), the integer \(b^e-1\) divides
\(b^n-b^{[n]_e}\). Thus \(b^nL_b(a)-F(n)\) is an integer, and
\begin{equation}\label{eq:grid}
 QL_b(a)\in\Z\quad\Longrightarrow\quad F(n)\in Q^{-1}\Z
 \quad(n\ge0).
\end{equation}

Keeping \(n\equiv30\bmod 2^k\) for every \(k\ge1\) forces \(n=30\),
since every power of \(2\) divides \(n-30\). An ordinary integer cannot
then also satisfy \(n\equiv23\bmod 5\). The Chinese remainder theorem
realizes each finite list of these congruences on a progression.
Matching finitely many summands still allows \(T_e(n)>1/b\) for large
\(e\mid n+1\). Averaging the absolute tail on the progression will put
the prescribed value on the grid.

In general choose a nonnegative integer \(c_p\) for each prime \(p\),
all drawn from a finite set \(C\). For \(x=(c_p)_p\), let \(x_e\) be the
unique residue in \([0,e)\) congruent to \(c_p\) modulo every exact prime
power \(p^v\parallel e\), by the Chinese remainder theorem. In particular,
\(x_1=0\), and \(x_e\equiv x_g\bmod g\) for \(g\mid e\).
Write \(T_e(x)=b^{x_e}/(b^e-1)\).

\begin{lemma}\label{lem:grid}
Suppose \(S(a)<\infty\) and \(QL_b(a)\in\Z\) for some positive
integer \(Q\). For every such choice \(x\), the series
\(F(x)=\sum_{e\ge1}a_eT_e(x)\) converges absolutely and lies in
\(Q^{-1}\Z\).
\end{lemma}

\begin{proof}
We approximate the prescribed residues by the progression
\(n\equiv x_M\bmod M\). Fix \(M\), and write \(A(e,M)\) for the
limiting mean of \(T_e(n)\) on this progression. If \(g=\gcd(e,M)\),
one period visits each of \(x_g,x_g+g,\ldots,x_g+e-g\) once. With
\(u=g-x_g\ge1\), summing the geometric progression gives the mean
\begin{equation}\label{eq:mean}
 A(e,M)=\frac{g}{e}\frac{b^{x_g}}{b^g-1}
       =\frac{g}{e}\frac{b^{-u}}{1-b^{-g}}.
\end{equation}
At the zero residue this is Cook's progression average
\cite[Appendix~A, (8)]{cook}. Jha uses the corresponding periodic
kernel and conditions at one prime \cite[Proposition~2.1]{jha}.
Here we need a bound uniform in \(M\) when different primes receive
different prescribed values.

Each \(p^v\parallel g\) divides \(u+c_p\), since \(x_g\equiv c_p\bmod
p^v\). Hence
\begin{equation}\label{eq:product}
 g\ \bigm|\ \prod_{c\in C}(u+c).
\end{equation}
The positive integer on the right grows polynomially in \(u\).
Multiplying by \(b^{-u}\) and using \eqref{eq:mean} gives
\(A(e,M)\le K/e\) with \(K=K(b,C)\). Taking \(M=e\) gives
\(T_e(x)\le K/e\), proving absolute convergence.

We next justify averaging an infinite sum while \(M\) is fixed. For
positive integers \(X,j\), the number of \(0\le n<X\) with \(e\mid n+j\)
is at most \((X+j)/e\), by counting positive multiples of \(e\).
Using \eqref{eq:kernel} gives
\[
 \frac1X\sum_{0\le n<X}\sum_{e>Y}|a_e|T_e(n)
 \ \le\
 \left(\sum_{j\ge1} b^{-j}(1+j/X)\right)\sum_{e>Y}\frac{|a_e|}{e}.
\]
The progression has density \(1/M\), so restricting the mean to that
progression costs at most a factor \(M\) in the limit superior.
For fixed \(M\) the right-hand tail still tends to zero as \(Y\to\infty\).
Consequently, for every \(Z\) the limiting progression mean of
\(\sum_{e>Z}|a_e|T_e(n)\) equals \(\sum_{e>Z}|a_e|A(e,M)\).

Now take \(M=\lcm(1,\ldots,Z)\). The first \(Z\) terms of \(F(n)\)
and \(F(x)\) agree on the progression. By \eqref{eq:grid}, the distance
from \(F(x)\) to the grid is at most \(|F(n)-F(x)|\) for each such
\(n\). Averaging this inequality and bounding both absolute tails yields
\[
 \dist(F(x),Q^{-1}\Z)
 \le \sum_{e>Z}|a_e|\bigl(A(e,M)+T_e(x)\bigr)
 \le 2K\sum_{e>Z}\frac{|a_e|}{e}.
\]
The last bound is uniform in \(M\), so we can now let \(Z\to\infty\).
The grid is closed, giving the assertion.
\end{proof}

At \(x=0\) these are Cook's two limits \cite[Appendix~A, (8)--(9)]{cook}.
For nonnegative weights of infinite support, \(F(n)-F(0)>0\) whenever
\(n>0\). Each term is nonnegative and some supported \(e>n\) contributes
strictly positively. The weighted estimates just proved give progression
means tending to zero, whereas rationality forces every positive
displacement to be at least \(1/Q\). With signed weights we need a
different reason for nonvanishing.

\section{Isolating one exponent}\label{sec:isolate}

The summand \(T_e(x)=b^{-(e-x_e)}/(1-b^{-e})\) decays exponentially
in the distance to the \emph{next} multiple of \(e\). For a supported
exponent \(d\), we arrange one small distance at \(d\) and much larger
distances for every other contribution from a multiple of \(d\).

Take \(d=35\) and start all coordinates at \(30\). The alternatives at
\(5\) and \(7\) are \(23\) and \(20\), respectively. The set \(I\)
records which coordinates change.
\[
 \begin{array}{c@{\qquad}rrrr}
 \toprule
 I&\varnothing&\{5\}&\{7\}&\{5,7\}\\
 \midrule
 7-x_7&5&5&1&1\\
 35-x_{35}&5&12&15&22\\
 70-x_{70}&40&12&50&22\\
 \bottomrule
 \end{array}
\]
At \(e=7\) the signs \(+,-,-,+\) cancel both pairs, including the
two large distance-one terms, for every \(a_7\). This is why we subtract
before taking absolute values. In the \(\{5\}\) column \(x_{35}=23\)
lifts to the even residue \(x_{70}=58\), giving distance \(12\) in
both surviving rows.

For \(d\mid e\), the positive distance \(e-x_e\) is congruent to
\(d-x_d\) modulo \(d\), so it is at least \(d-x_d\). It suffices to
separate the residues modulo \(d\). A shift of \(k_p d/p\) covers the fraction \(k_p/p\)
of a full period modulo \(d\). To separate every changed point from the
initial one, we keep every nonempty sum of these fractions away from
the integers.

\begin{lemma}\label{lem:steps}
Let \(P\) be the set of primes dividing \(d>1\), let \(r=|P|\), and
put \(\delta=1/(4(r+1)2^r)\). There are integers \(1\le k_p<p\)
for \(p\in P\) such that, for every nonempty \(I\subseteq P\),
\begin{equation}\label{eq:steps}
 \dist\left(\sum_{p\in I}\frac{k_p}{p},\Z\right)\ge\delta.
\end{equation}
Moreover, \(\delta d=d^{1-o(1)}\) as \(d\to\infty\).
\end{lemma}

\begin{proof}
Choose the \(k_p\) independently and uniformly in \(\{1,\ldots,p-1\}\).
For fixed nonempty \(I\), put \(D=\prod_{p\in I}p\). Modulo \(p\in I\),
the integer \(\sum_{q\in I}k_qD/q\) equals \(k_pD/p\), a uniform
nonzero residue. Thus the numerator of the sum in \eqref{eq:steps}
over the denominator \(D\) is uniform on the units modulo \(D\).
At most \(2\delta D\) nonzero residues are within distance \(<\delta D\)
of a multiple of \(D\). Since the \(i\)th smallest prime of \(I\)
is at least \(i+1\),
\[
 \frac{D}{\varphi(D)}=\prod_{p\in I}\frac p{p-1}
 \le\prod_{i=1}^{|I|}\frac{i+1}{i}=|I|+1\le r+1 .
\]
Here \(\varphi\) is Euler's totient. The probability of failure for any
nonempty \(I\) is at most \((2^r-1)\,2\delta(r+1)<1/2\), by the
union bound. Finally \(d\ge(r+1)!\), hence \(r=o(\log d)\) and
\(\log(1/\delta)=o(\log d)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A finitely supported sum is rational. Suppose that the support is
infinite and \(QL_b(a)\in\Z\) for some positive integer \(Q\).
Take a large supported \(d\), use the notation of Lemma~\ref{lem:steps},
and set
\[
 h=\lfloor\sqrt d\rfloor,\qquad t=d-h,\qquad H=\delta d-h.
\]
The initial distance \(h\) grows fast enough that \(d\,b^{-h}\to0\),
but is much smaller than the separation \(\delta d\). For each
\(I\subseteq P\), form a point \(x(I)\) by taking the coordinate
\(t-k_p d/p\) at \(p\in I\) and \(t\) at every other prime. The
singleton case of \eqref{eq:steps} gives \(1-k_p/p\ge\delta\), so
every changed coordinate is at least \(H>0\) for large \(d\).
All the coordinates lie in \([0,d]\) and take at most \(r+1\) values.
By Lemma~\ref{lem:grid} the alternating difference
\begin{equation}\label{eq:delta}
 \Delta_d=\sum_{I\subseteq P}(-1)^{|I|}F(x(I))
 \quad\text{belongs to }Q^{-1}\Z .
\end{equation}
We will show that \(b^h\Delta_d=a_d+o(1)\), so rounding to the nearest
integer recovers \(a_d\) for all sufficiently large supported \(d\).
This calls for an error \(o(b^{-h})\) in the unscaled difference.

If \(d\nmid e\), there is some \(p\in P\) with \(v_p(e)<v_p(d)\),
where \(v_p\) denotes the exponent of \(p\) in the factorization.
Changing the \(p\)-coordinate by \(k_pd/p\) preserves its residue
modulo \(p^{v_p(e)}\) and leaves all other prime coordinates unchanged.
Pairing subsets that differ at \(p\) cancels the entire \(e\)-term
in \eqref{eq:delta}. Absolute convergence at the finitely many points
justifies doing this term by term. Cook obtains a related cancellation
by taking prime-power differences of divisor coefficients
\cite[Lemma~6.57]{cook-companion}. Our differences act on the values
of \(F\) in the grid. We still have to bound every surviving multiple of \(d\).

At \(I=\varnothing\) every coordinate is \(t\), so \(x(\varnothing)_e=t\)
for \(e\ge d\). The \(d\)-term is exactly \(a_d b^{-h}/(1-b^{-d})\).
Every proper multiple \(e\) is at least \(2d\), and their total absolute
contribution is bounded by
\begin{equation}\label{eq:central}
 S(a)\sup_{e\ge2d}\frac{e\,b^{t-e}}{1-b^{-e}}
 \ll_b S(a)\,d\,b^{-d-h}.
\end{equation}

For a nonempty \(I\), reduction at each exact prime power dividing \(d\)
gives
\[
 x(I)_d\equiv t-\sum_{p\in I}k_p d/p \pmod d.
\]
Indeed, at \(p\in P\) each shift indexed by a different prime is
divisible by \(p^{v_p(d)}\). Thus for any \(d\mid e\) the positive
distance \(u=e-x(I)_e\) is congruent modulo \(d\) to
\(h+d\sum_{p\in I}k_p/p\). By \eqref{eq:steps}, adding \(h\) to the
latter sum of shifts leaves distance at least \(\delta d-h=H\) from
every multiple of \(d\). In particular \(u\ge H\).

The weights are summable after division by \(e\), so we must control
\(e\,T_e(x(I))\). For the set \(C_I\) of coordinate values of \(x(I)\),
the divisibility \eqref{eq:product} with modulus \(e\) gives
\[
 e\le\prod_{c\in C_I}(u+c)\le (d+u)^{r+1}.
\]
For instance, at the \(\{5\}\) corner of the table, every exponent
giving distance \(12\) divides \((12+23)(12+30)\).
Summing \(|a_e|/e\) and then summing over the nonempty
subsets bounds their entire contribution in absolute value by
\begin{equation}\label{eq:other}
 \frac{2^r S(a)}{1-b^{-1}}\,
       \sup_{u\ge H}(d+u)^{r+1}b^{-u}=o(b^{-h}).
\end{equation}
To see the decay explicitly, \(d^{3/4}/2\le H\le d\) for large \(d\)
by Lemma~\ref{lem:steps}. The logarithmic derivative of the expression
under the supremum is \((r+1)/(d+u)-\log b<0\), so its maximum over
real \(u\ge H\) is at \(H\). There \(\log(2^r(d+H)^{r+1})
=O((\log d)^2)\), whereas \(H-h\ge d^{3/4}/2-\sqrt d\).

Combining \eqref{eq:central} and \eqref{eq:other} with the surviving
\(d\)-term yields
\begin{equation}\label{eq:main-estimate}
 b^h\Delta_d=\frac{a_d}{1-b^{-d}}+o(1)=a_d+o(1).
\end{equation}
Indeed, the denominator correction has magnitude
\(|a_d|/(b^d-1)\le dS(a)/(b^d-1)\to0\). For fixed \(b\) and \(S(a)\)
the error is uniform along the support, so eventually
\(|b^h\Delta_d-a_d|<1/2\). Since \(|a_d|\ge1\), this gives \(\Delta_d\ne0\).
Also \(|a_d|\le dS(a)\) gives
\(|\Delta_d|\ll_b (dS(a)+1)b^{-h}\to0\). This contradicts
\eqref{eq:delta}, in which every nonzero value has magnitude at least
\(1/Q\).
\end{proof}

\section{Other denominators and examples}\label{sec:scope}

\begin{corollary}\label{cor:variants}
For each integer \(b\ge2\) and integer sequence \(a\) with \(S(a)<\infty\),
each of the two sums
\[
 \sum_{d\ge1}\frac{a_d}{b^d+1},\qquad
 \sum_{d\ge1}\frac{a_d}{(-b)^d-1}
\]
is rational if and only if \(a\) has finite support.
\end{corollary}
\begin{proof}
The identity \(1/(z+1)=1/(z-1)-2/(z^2-1)\) writes the first sum as
\(L_b(c)\), where \(c_m=a_m\) for odd \(m\) and
\(c_{2d}=a_{2d}-2a_d\). Then \(S(c)\le2S(a)\). If \(c\) vanishes
beyond \(N\), a nonzero \(a_d\) with \(d>N\) would force
\(a_{2^k d}=2^k a_d\) for every \(k\). These terms alone would
contribute \(|a_d|/d\) infinitely often to \(S(a)\). Thus \(c\)
has finite support exactly when \(a\) does. Apply Theorem~\ref{thm:main}.

For the second sum, each odd \(d\) contributes
\(-a_d/(b^d+1)\), which gives weight \(-a_d\) at \(d\) and
\(2a_d\) at \(2d\) in base \(b\). Even exponents keep their original
terms. The new weighted sum of absolute coefficients is at most \(2S(a)\).
Its odd coefficients recover all the original odd weights. Once these
are known, subtracting their contributions at the doubled indices recovers
all the original even weights. Finite support is therefore equivalent
in the two representations, and Theorem~\ref{thm:main} applies again.
\end{proof}

For an example with overlapping factors, let \(p_j\) be the \(j\)th odd
prime and take all exponents \(d_{j,k}=2^k p_jp_{j+1}\), \(j\ge1\),
\(k\ge0\). They are distinct by unique factorization, and their
reciprocals sum to \(2\sum_j (p_jp_{j+1})^{-1}\le2\sum_j p_j^{-2}<\infty\).
Giving each exponent either sign therefore gives an irrational sum for
all three denominators. Adjacent prime pairs share a factor, and each
\(d_{j,k}\) divides every later exponent in its own chain.

Without the summability hypothesis even bounded nonnegative weights can
give a rational infinite sum. Apply Kova\v{c} and Tao's two-base theorem
\cite[Theorem~2.3]{kt} to \(2\) and \(4\). Its strict inequality holds
because \(1/(2-1)+1/(4-1)=4/3>1\). There are sets \(A,B\subseteq\N\),
at least one infinite, for which
\[
 \sum_{n\in A}\frac1{2^n-1}+\sum_{n\in B}\frac1{4^n-1}
 \quad\text{is rational}.
\]
Write \(2B=\{2n:n\in B\}\). Since \(4^n=2^{2n}\), the coefficient
at exponent \(d\) in base two is \(\ind_A(d)+\ind_{2B}(d)\), which
belongs to \(\{0,1,2\}\). The support is infinite, so Theorem~\ref{thm:main}
forces its weighted reciprocal sum to diverge. Overlapping selections may
give weight \(2\). The question whether every infinite base-two
\emph{indicator} subseries is irrational remains open.

With signs, a rational example follows from the M\"obius function
\(\mu\). An absolutely convergent geometric expansion gives
\[
 \sum_{d\ge1}\frac{\mu(d)}{b^d-1}
 =\sum_{n\ge1}b^{-n}\sum_{d\mid n}\mu(d)=\frac1b.
\]
Here \(S(\mu)\) diverges already on the primes. For the plus denominator
a rational example occurs on a single chain of exponents. The identity
in the proof of Corollary~\ref{cor:variants} telescopes to
\(\sum_{k\ge0}2^k/(b^{2^k}+1)=1/(b-1)\). The support has reciprocal
sum \(\sum_{k\ge0}2^{-k}=2\). Each exponent \(d=2^k\) contributes
\(2^k/2^k=1\) to \(S(a)\), so \(S(a)\) diverges.

\section*{Verification}
On November 29, 2026 an independent AI reviewer checked the mathematical
argument in the working proof, including \eqref{eq:main-estimate}, the
linear relations and both denominator variants. A separate exposition
review examined the first typeset edition. The mathematical review's
script, \texttt{python3 checks/independent\_checks.py}, reproduces
12,960 exact progression means, 4,210 mixed-difference cancellations
and checks on the surviving multiples. The worked example at \(d=35\)
and a larger example at \(d=3360\) can be reproduced with
\texttt{python3 checks/check\_corners.py}.

\end{document}